\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[final,hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{
 pdftitle={Learning monotone decision trees with arbitrarily nested graph gates},
 pdfauthor={Nazeeh Abdul-Hadi},
 pdfsubject={Learning with membership queries under the uniform distribution},
 pdfkeywords={Decision trees, monotone Boolean functions, composition, certificates}}
\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\eps}{\varepsilon}
\newcommand{\bits}{\{0,1\}}

\newcommand{\EE}{\mathbb E}

\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\class}{\mathcal G}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\newcommand{\co}{\mathcal C}

\newcommand{\depth}{\mathsf{D}}
\title[Arbitrarily nested graph gates]{Learning monotone decision trees\\with arbitrarily nested graph gates}
\author{Nazeeh Abdul-Hadi}
\date{}

\begin{document}

\begin{abstract}
A graph gate asks whether the selected vertices contain an edge.
We give a deterministic membership-query learner for increasing
Boolean functions with an unknown $s$-leaf decision tree and a
hidden expression using graph gates, their duals, small increasing
gates and dominant tests. The graphs may have arbitrarily many
vertices, the nesting is unrestricted, and the two branches of a
dominant test may use the same variables. For small gates of at
most logarithmic arity, the learner writes a single ordinary
decision tree of uniform error at most $\eps$ in time polynomial
in $n,s,1/\eps$.

The main step bounds the cost of evaluating a graph on disjoint
Boolean blocks. We group assignments to disjunctions by the inputs
they force. A fourth moment estimate counts these groups against
a hidden tree that can interleave the blocks. A second comparison
controls the largest cost. We also give a weighted vertex-query
algorithm that uses a matching to reduce the size of a minimax
search. The general monotone learning question remains open.
\end{abstract}
\maketitle

\section{Introduction}

A learner can ask for the value of an unknown rule at any input.
It must return an ordinary binary decision tree, including a copy
of each subtree wherever that subtree is used. How much does the
output requirement cost when the rule is increasing?

We study Section~4 of Blanc, Lange, Qiao and Tan~\cite{BLQTopen}.
The target $f\colon\bits^n\to\bits$ is increasing in the
coordinatewise order. An ordinary decision tree with at most $s$
leaves computes $f$ exactly. Given $n$, $s\ge1$, a rational
$0<\eps<1$ and membership queries to $f$, the goal is to write
a tree $T$ satisfying
\[
             \Pr_{x\ \mathrm{uniform}}[T(x)\ne f(x)]\le\eps
\]
in randomized polynomial time with success probability at least
$2/3$. The output may have more than $s$ leaves and may lose
monotonicity. This is the weakly proper convention. Our result
uses a structural assumption. It is deterministic, including
the selection of the tests in the output tree.

\subsection{Hidden expressions}

We allow graph gates on any number of vertices. Each vertex has
a bit, and the output is one when some edge has both endpoints
one. We allow singleton edges, which suffice individually.
These gates are precisely the increasing $2$-DNFs, up to
constants. The dual of $g$ is $x\mapsto 1-g(1-x)$. The dual
gates are the increasing $2$-CNFs.

In an increasing function, a position $i$ is \emph{dominant}
if transferring a one from any other position to the empty
position $i$ never lowers the value. A test at $i$ with the
two restricted functions as its branches is then called a
dominant test. For example, any largest positive weight in a
nonconstant positive weighted threshold gives such a test.

\begin{definition}\label{def:class}
For an integer $d\ge2$, let $\class_d$ be generated by the
following operations on finite sets of positions.
\begin{enumerate}
\item Use any increasing gate on at most $d$ positions, including
constants and literals.
\item Use any graph gate or its dual.
\item In an expression replace a position by an expression on
fresh variables. The replacement computes a single bit, used
everywhere that position occurs.
\item Use a dominant test whose two cofactors are expressions
on the remaining positions. They may have overlapping supports.
\end{enumerate}
Relabeling and omission of irrelevant positions are allowed.
The test in the last operation must give an increasing function.
\end{definition}

A block replacing the tested position in a dominant test is
disjoint from both branches. A position used by both branches
is consistent across them. In particular the class allows nested
thresholds with unequal weights. It also allows graph gates
without any interchangeable vertices.

\begin{theorem}\label{th:main}
Suppose $f\in\class_d$ and some decision tree with at most $s$
leaves computes $f$. There is a deterministic membership-query
learner that writes one tree of uniform error at most $\eps$
in total time
\[
                       2^{O(d)}\poly(n,s,1/\eps).
\]
It needs neither the expression nor the tree, and the arity bound
can be dispensed with. It may use the depth cutoff
\[
  3\bigl(512\ceil{\log s}+\ceil{\log(2/\eps)}\bigr).
\]
\end{theorem}

Logarithms are binary. The cost of reading the numerical parameters
is understood. One can round the required accuracy down to a dyadic
value within a factor two. In particular the time is polynomial
for $d=O(\log(2ns/\eps))$. The bound on $d$ refers only to the
first operation. There is no bound on the number of graph gates
along a path.

\subsection{What changes when two inputs compete}

For a positive integer $m$, take a clique on $m$ vertices with a
private neighbor at each vertex. Two selected clique vertices
suffice. With exactly one selected clique vertex, its private
neighbor decides the answer. A learner can delay the computation
of all private neighbors until the choice is made. Now put two
recursive copies at two \emph{clique} vertices. They share a
positive term. The choice of which one to evaluate can no longer
be made just by waiting for the other inputs to be decided.

The recovery theorem of~\cite{Width} finds the whole expression,
including both lists of minimal certificates, independently of
height. Its tree construction has a height parameter. A set of
inputs at a width gate may be marked if no minimal certificate of
either sign contains two of them. A path pays one each time it
passes to an unmarked input at a width gate. The time estimate
is polynomial for bounded maximum payment. In the recursive
clique example that payment can grow in every representation
with the specified small-gate bound. We return to this family
in Section~\ref{sec:examples}.

Here we use a different construction after recovery. At a graph
gate the children on disjoint variables are the \emph{slots}.
Separate out the slots computing disjunctions. A probe of such a
slot can be made predicting zero at every bit, at cost at most
one mistake and no mistakes on a zero result. A one can force
other slots to be tested. For each possible set of forced slots
we keep certain maximal assignments to the disjunctions. We call
these records profiles. Their weights include the cost of
computing what remains.

Two comparisons with the hidden tree are needed. An experiment
that keeps a block undecided until its final bit gives a bound on
a fourth moment over all profiles. The number of profiles that
can reach one negative leaf is central to this calculation.
A deterministic choice at the same splits bounds the largest
price. Combining these estimates pays for the algorithm even
when there are many gates on a path. At no step does the
algorithm know the hidden tree.

\subsection{A weighted depth result}

On a known graph $G$ with positive integer costs $K_i$ for
probing vertices, write $\depth_K(G)$ for the minimum over
decision trees of the largest total probe cost on an input.
The problem is to detect a selected edge. We use the following
independent result on ordinary graphs with no singleton edges.
A cover is minimal by inclusion unless a minimum is specified.

\begin{theorem}\label{th:cover}
Given a vertex cover $C$ of $G$, one can compute a decision tree
of worst cost $d_G$ with
\[
           \depth_K(G)\le d_G\le\depth_{K+\mathbf 1}(G)
\]
in time $2^{O(\sum_{i\in C} K_i)}\poly(|G|,\mathrm{bits}(K))$
using a shared representation. Every queried occurrence is charged.
One can write out the ordinary tree in additional time polynomial
in the size of that tree and the representation.
\end{theorem}

The distinction between a shared plan and its expansion matters.
For the learning theorem we bound the time for the entire expansion
through the required depth. Theorem~\ref{th:cover} by itself
makes no small-output claim for complete expansion.

\begin{corollary}\label{co:depth}
For an unweighted graph with a given vertex cover of size $a$,
a strategy of depth at most $(1+\eta)$ times optimal, for
$0<\eta\le1$, can be computed in the same representation in
$2^{O(a/\eta)}\poly(|G|)$ time.
\end{corollary}
\begin{proof}
Use $K_i=\ceil{1/\eta}$ at every vertex and divide the two cost
bounds by this common number.
\end{proof}

\subsection{Prior work}

O'Donnell and Servedio~\cite{OS} gave polynomial-time learning of
monotone decision trees at fixed accuracy under the uniform law
using random examples, allowing another hypothesis representation. Blanc,
Lange, Qiao and Tan~\cite{BLQT} give an almost-polynomial-time
proper learner. Their monotone case also uses random examples.
In the unrestricted case Wang~\cite[Theorem~1.1 and Appendix~B]{Wang}
gives a conditional obstruction even for uniform error and adaptive
membership queries. The unrestricted reduction does not settle
the monotone milestone.

Learning the structure of a formula and writing a decision tree
from that structure are separate tasks. Bshouty, Hancock and
Hellerstein~\cite{BHH} study the first problem for read-once
formulas over generalized bases. We use the disjoint substitution
and dominant-test results of~\cite{Substitution} and the width-gate
recovery algorithm of~\cite{Width}. The related
paper~\cite{ReadOnce} uses symmetry classes and optimal strategies
at the level of a gate. The methods of~\cite{Profiles,Forgetting,Faces}
use certificate counts or restrictions representing the remaining
function. Our profiles at a gate are indexed by maximal sets and
their forced neighbors. They need not specify a restriction
representing an earlier path in the unknown tree.

Dahiya and Mahajan~\cite{DM} study rank under composition with
weighted outer decision trees. Our proof compares a sum over
different outer problems with an arbitrary tree on the raw bits.
Allen, Hellerstein, Kletenik and \"Unl\"uyurt~\cite{AHKU} study
expected cost for monotone DNF evaluation under product laws.
Amarilli and Amsterdamer~\cite{AA} study worst-case evaluation,
including evasiveness for acyclic monotone $2$-DNF.
Theorem~\ref{th:cover} gives a comparison between two vertex
price vectors for arbitrary graphs. Section~\ref{sec:matching}
shows why the algorithm can exceed the optimum at the original
prices.

\section{Moving costly tests earlier}\label{sec:matching}

Let zero inputs mean assignments containing no selected edge.
An exact decision tree may stop as soon as the remaining function
is constant. With this convention the maximum cost is realized
on a zero input, for any nonconstant increasing function.
Indeed every proper prefix ending just before a further query
has a zero completion. Thus even the last query on a positive
input is included on some zero path of at least the same cost.
The assertion for a constant zero function is immediate.

\begin{proof}[Proof of Theorem~\ref{th:cover}]
Write $I=V(G)\setminus C$, an independent set. Match $K_i$
copies of each vertex $i\in C$ to its neighbors in $I$, using
one copy of each member of $I$. Use any maximal matching.
Let $S\subseteq C$ consist of the vertices whose copies are
all matched. For each $i\in S$ reserve its $K_i$ distinct matched
neighbors. These reserves are disjoint. If $B=\sum_{i\in C} K_i$,
then
\begin{equation}\label{eq:kernel}
                   |N(C\setminus S)\cap I|\le B .
\end{equation}
In fact all the vertices counted on the left are matched, since
every vertex of $C\setminus S$ has an unmatched copy.

Ask the vertices of $S$ in a fixed order. Ask every remaining
vertex forced by a selected vertex, stopping at any positive
answer among these forced tests. We always stop if the function
is determined. Consider a continuing branch after these tests.
Only vertices of $C\setminus S$ and their neighbors in $I$ can
still be relevant. By~\eqref{eq:kernel} there are at most $2B$
of these. Find an optimal $K$-cost plan on them by dynamic
programming. A position is undecided, zero or one. At each
nonconstant state minimize over next positions the price plus
the larger of the two continuation costs. This recurrence is
exact by induction.

For the cost proof, take an optimal $(K+\mathbf 1)$-cost
comparison tree. After the early tests one could simply follow
that tree, replaying already known answers for free. Fix a
zero input and write $P$ for the vertices queried by the
comparison. Any vertex forced after testing $S$ belongs to
$P$. It has a selected neighbor, so flipping the vertex alone
would otherwise contradict the zero leaf. A skipped $i\in S$
requires all its neighbors in $P$ with answer zero. In fact
any unqueried neighbor and $i$ could be set simultaneously
to one. A neighbor observed to be one would require $i$ to
be queried. Using the reserves gives
\[
             \sum_{i\in S\setminus P} K_i\le |P|,
        \qquad
             \sum_{i\in S\cup P} K_i\le\sum_{i\in P}(K_i+1).
\]
The replay strategy has cost at most the second right hand side
on this input. On each remaining subcube the dynamic program
can do at least as well in the worst case. A replay can fix any
irrelevant variables in advance on that subcube. The observation
on zero inputs proves the required bound for every prefix.

There are at most $2^{|S|}$ assignments to the early set.
Each list of forced tests has only one continuing answer per
test. The table on the remaining vertices has at most $3^{2B}$
entries. One may match greedily by counting copies, with no
need to allocate an array of a binary-encoded length. This
proves the time and representation claims.
\end{proof}

\begin{remark}\label{ex:five}
Use vertices $0,\ldots,4$ and edges $02,03,04,13,14$, all
prices one. Testing vertex $0$ first leaves at most three
queries on either answer. On fixing vertex $1$ to zero the
function is $x_0(x_2\lor x_3\lor x_4)$. The corresponding star
has depth four. For example, its multilinear polynomial has
degree four, and a depth-$h$ tree has degree at most $h$ by
expanding its leaves. Thus the optimum is four.

Take $C=\{2,3,4\}$ and match $2$ to $0$ and $3$ to $1$.
The rule above tests $2,3$ first. Two zero answers leave the
star $x_4(x_0\lor x_1)$ of depth three. The depth has increased
to five. The extra units in the proof cannot simply be removed
for this rule.
\end{remark}

\section{Recovery and the comparison quantities}\label{sec:prelim}

\subsection{What the learner knows}

A term of sign $b$ is a minimal set of positions which, when
all set to $b$, force answer $b$. These are the minimal
certificates of an increasing function, with redundant literals
omitted. If a certificate forces one, setting all its unspecified
positions low shows that its zeroes are unnecessary. The argument
for zero is dual. We call the two lists together the signed terms.
A positive term corresponds to a minimal one of the function,
and a negative term to a maximal zero.

\begin{proposition}[Recovery input to this paper]\label{pr:recovery}
For a target in Theorem~\ref{th:main}, an exact expression in
Definition~\ref{def:class} and its signed terms can be recovered
using membership queries in $2^{O(d)}\poly(n,s)$ time.
Every gate needed by the subsequent construction can be given
with its signed terms. No mark or other cost information is
needed.
\end{proposition}
\begin{proof}
This is the recovery part of~\cite[Theorem~1.3 and
Proposition~2.3]{Width} at $k=2$. We explain the interface and
the bounds that will also be used with trial values of $d$.

A leaf fixes at most one extremal point of its label among
extremal points of that sign. Indeed, if two minimal ones
occurred in the leaf, so would their intersection. The maximal
zero case uses the union. Thus there are at most $s$ signed
terms, also for any restriction. Pinning positions projects
the terms. Discard any term contradicting the pins, erase
the fixed positions in the others, and minimize for each sign.
For completeness, append the matching pins to a term of the
restriction and shrink to a full term. Minimality ensures that
every free position in the original restricted term is retained.

The procedure of~\cite[Section~2]{Width} tries decompositions
and dominant tests on provisional lists. A failed verification
gives a fresh term. A full term can be checked by querying its
extremal point and the single deletions. A proposed complete
list of both signs, if verified at its points, covers the entire
cube. At a terminal task larger than the trial arity the
procedure tries each orientation, listing the terms of size at
most two and generating the opposite list with a cap of $s+1$.
A cap hit cannot certify a complete correct list. The algorithm
then obtains a discrepancy as in that proof. The structural
promise ensures that a terminal task can be handled by the
available gates.

The cost bound up to an insufficiency report also holds in a
trial with too small an arity. The potential used for recursive
calls in~\cite[Lemma~2.1]{Width} depends on the genuine known
terms and the number of free positions. The cap in the terminal
procedure limits the work even on false candidates. The trial
either reports insufficiency, supplies a verified expression,
or obtains a new term and repeats, at most $s$ times with a new
term. Thus one may try $d=2,4,8,\ldots$, capping the last
trial at $n$ for $n>2$. A correct trial occurs by the first
bound at least as large as the promised arity. Alternatively use
the interleaving of~\cite[Corollary~8.1]{Width}. No arity
advice is needed.

When passing down a hierarchy, we have an expression in formal
slots and the actual functions bound to those slots. Substituting
disjoint nonconstant increasing functions replaces each term by
the unions of the corresponding same-sign terms, one per
participating child. These unions are distinct and minimal by
the single-deletion test. This is the substitution rule
of~\cite[Lemma~2.4]{Substitution}. A live slot can be exposed
by fixing the others to a pivotal edge. The surrounding positions
are independently realizable, so each needed block is a restriction
of the target. A dominant cofactor is exposed by fixing the
tested slot. Partially expanded expressions are also restrictions
up to renaming, by restricting each as yet unexpanded block to a
literal. In particular the size and term count bounds continue
to hold throughout the construction. Constants and ignored inputs
can be removed.
\end{proof}

\subsection{Trees measuring the price of a block}

A cherry is a node with two leaf children. Let $V(F)$ be the
minimum cherry count of an exact decision tree for $F$.
Constants have $V=0$ and a live (nonconstant) function has
$V\ge1$. We have $2V(F)\le s$ if $F$ has an $s$-leaf tree. A
live function has $V=1$ if and only if it has a chain tree,
in which at every test at most one child is internal. In the
increasing case one can recognize and construct such a tree by
repeatedly looking for a position with a constant cofactor and
passing to the other cofactor. Any such choice works when a
chain exists, by closure under restrictions.

For $b\in\bits$ use the directional quantity $U_b$ from
\cite[Section~5]{Substitution}. A constant $c$ has
$U_b(c)=\mathbf1_{\{c=b\}}$. At a live function one may stop
and pay $2V(F)$, or split at a relevant position and pay the
sum of the two directional quantities. Take the minimum.
We use the following facts.
\begin{enumerate}
\item $V$ and $U_b$ do not increase under restrictions. On
a live function $V\le U_b\le2V$, with $U_b=1$ precisely when
the $b$-fiber is a subcube.
\item If $F=g(J_1,\ldots,J_m)$ is a live increasing composition
on disjoint live increasing blocks, and $N$ is a negative
term of $g$, then
\begin{equation}\label{eq:negative}
               \prod_{i\in N} U_0(J_i)\le U_0(F).
\end{equation}
\end{enumerate}
The first fact follows by pruning and the directional recurrence
\cite[Lemma~5.1]{Substitution}. The second is
\cite[Corollary~4.2]{Width}. It also follows by exposing the
disjunction of the slots of $N$, pinning all others high,
and applying the directional product inequality.
An increasing live function with $U_0=1$ is a disjunction of
its relevant bits. The analogous statement for $U_1$ gives a
conjunction.

\subsection{Fees}

A strategy predicts each bit just before testing it. Its fee is
a computed upper bound on the number of mistakes on \emph{every}
prefix through a common horizon $L$. A strategy must determine
the correct answer whenever it stops before $L$. It may be
interrupted without an answer at $L$. We charge the full fee for
a call to a block even when it is interrupted, except where
a cheaper rule for a specified outcome is justified. Pinned
bits may be replayed for free. The horizon and the accounting
for replay are given in Section~\ref{sec:assemble}.

The following choice of constants leaves room for the fourth
moment argument. Write
\begin{equation}\label{eq:capital}
 P=512,\qquad \co(F)=V(F)^{432} U_0(F)^{40} U_1(F)^{40},
 \qquad M(F)=\log\co(F)
\end{equation}
with $M$ used only on live functions. We construct integer fees
$K$ satisfying
\begin{equation}\label{eq:fee}
\begin{aligned}
 K(F)&=0 &&\text{on constants},\\
 K(F)&=1 &&\text{if } V(F)=1,\\
 1\le K(F)&\le M(F)-220 &&\text{if }V(F)\ge2 .
\end{aligned}
\end{equation}
The learner computes neither $V$ nor $U_b$ nor $M$. A chain
predicts continuation up to its last bit, allowing at most one
mistake. For a subcube fiber one may instead predict every pin of
the fiber and stop at the first failure. Reaching that fiber then
costs zero. A literal can use either prediction.

For a live function write $v=V(F)$. We have
\begin{equation}\label{eq:slack}
 P\log v\le M(F)\le P\log v+80,\qquad
             K(F)\le P\log v-140\quad(v\ge2).
\end{equation}
In particular any fee of one or two can be afforded at $v\ge2$.

\begin{lemma}\label{le:savings}
If a live $J$ is a restriction of $F$, then $M(J)\le M(F)$.
If $2V(J)\le V(F)$ the gain $M(F)-M(J)$ is at least $432$.
If for some $b$,
\begin{equation}\label{eq:step}
       U_b(J)\le V(F),\qquad 2V(J)\le U_b(F),
\end{equation}
then the gain is at least $40$.
\end{lemma}
\begin{proof}
Use monotonicity of all three factors in~\eqref{eq:capital}.
For the last claim use~\eqref{eq:step} on the product of
$40$ copies each of $V(J)$ and $U_b(J)$.
\end{proof}

\subsection{A block that is nearly as costly as the parent}

Write $v_i=V(J_i)$ for the slots of a live composition on
disjoint live blocks. Suppress all ignored slots. Call
a slot \emph{strong} if $v_i\ge2$ and \emph{large} if
$v_i>v/2$. We assume $v\ge2$ at a gate still to be handled.
For any slot $i$, its enabling set is the set of assignments to
the other raw bits for which the remaining function is $J_i$.

\begin{lemma}[Large inputs]\label{le:hull}
Among relevant slots there is at most one large input $i$.
If its enabling set is not
a subcube, then $M(J_i)+40\le M(F)$. If it is a subcube, its
pins are complete subcube fibers of other chain slots.
\end{lemma}
\begin{proof}
Apply~\cite[Lemmas~7.2 and 7.3]{Substitution}. For clarity,
if fixing the chain slots leaves the large input relevant but
does not give a projection onto it, the indicator of pivotality
changes along an edge of the remaining slots. This exposes an
AND or OR with another strong slot, requiring $v\ge2v_i$ by
the product bound. Thus the enabling set depends only on chain
slots. Two large inputs would have separately exposing assignments
to these slots, requiring at least the sum of their cherry counts.
This is the two-input case of~\cite[Lemma~7.1]{Width}.
The image of a subcube under disjoint slots is a subcube, so
each required fiber is itself a subcube. In the noncube case a
point of the hull outside the enabling set gives~\eqref{eq:step}
for the slot and one sign, by the comparison in
\cite[Lemma~7.2]{Substitution}. Apply Lemma~\ref{le:savings}.
\end{proof}

For any strong slot the learner can test whether the cube
alternative is available. In the other logical positions,
the pivotal assignments satisfy $g_{i=0}=0$ and $g_{i=1}=1$.
For each position check which of its two values still allow
pivotality. This just tests relevance after a pin by projecting
the terms. The allowed values describe the hull. Check that
its bottom forces $g_{i=1}=1$ and its top forces $g_{i=0}=0$.
By monotonicity this tests equality with the hull. Finally,
test the required fibers on the pinned slots. If they are
subcubes, checking all the corresponding raw pins, predicting
agreement, costs zero on success and one at the first failure.
Success leaves just $J_i$. Failure makes the function independent
of $J_i$, so the learner may use a plan in which slot $i$ has
been fixed in advance. Replay the pins already inspected.

\section{The graph calculation}\label{sec:profiles}

Fix a graph gate on disjoint live slots, after suppressing
irrelevant positions. It suffices to treat the positive
orientation. Duality preserves $V$, exchanges $U_0$ with $U_1$
and preserves $\co$. The chain predictions and the interpretation
of logical answers are reversed where necessary.

Let $F$ denote the original composition, with $v=V(F)\ge2$
and $M=M(F)$. Sometimes we will also run the procedure on a
restriction obtained by pinning one slot to zero in the positive
orientation. In that trial the quantities $v,M$ and the
definition of a large slot still refer to the original $F$.
Return a constant residual immediately at fee zero. In what
follows the task at hand is live. The bound for the ordinary
trial will hold under the following condition.
\begin{equation}\label{eq:trial}
\begin{gathered}
 \text{Every remaining strong slot with }2v_i>v\\
 \text{satisfies } K_i+260\le M,\qquad K_i=K(J_i).
\end{gathered}
\end{equation}
This condition need never be tested. It follows from
Lemma~\ref{le:hull} when the large slot has a noncube enabling
set in the original problem. It is vacuous after removing the
unique large slot.

\subsection{Disjunctions and forced vertices}

Let $X$ be the slots with $U_0(J_i)=1$, and let $Y$ consist
of all the other slots. We can recognize $X$ from the terms.
Its members are disjunctions of disjoint groups of raw
bits, including single bits. Probe each such slot by predicting
zero throughout its disjunction. The cost is at most one,
paid only on answer one. Among $Y$, call the slots with
$v_i=1$ \emph{weak}. All other members of $Y$ are strong.
We charge $K_i$ for a request to a member of $Y$ on either
answer.

For $R\subseteq X$ containing no term entirely within $X$,
put
\[
   A(R)=\{i\in Y:\{i\}\text{ is a term or }
                     \{i,j\}\text{ is an edge for some }j\in R\}.
\]
Here and below, terms of a graph without a specified sign are
positive terms. If precisely the vertices of $R$ are selected
in $X$, the problem left on $Y$ is to detect a selected vertex
of $A(R)$ or a selected edge of the graph induced outside
$A(R)$. Denote this problem by $G_{A(R)}$. We call $A(R)$ the
activated set. Its vertices must be zero on any zero input.

\begin{definition}\label{def:profile}
A profile consists of $J\subseteq X$ and $A=A(J)$, with $J$
maximal among the sets containing no $X$-term and activating
no vertex outside $A$. For this profile put
\[
   D_A=\depth_{K+\mathbf1}(G_A),\qquad
   e_{J,A}=D_A+|A| .
\]
The depth of the constant zero problem is zero.
\end{definition}

There is no requirement that $Y\setminus A$ be independent.
Given $R$ as above, we can extend $R$ to a profile with
$A=A(R)$ by adding vertices so long as the two conditions
are preserved. When applying this observation to a partial
assignment we may add vertices previously tested and found zero.
This counting argument leaves their physical values unchanged.

\begin{remark}\label{rem:profiles}
Consider $xz\lor xu\lor zw\lor uv\lor vw$ with $x,z$ literals
and each of $u,v,w$ a conjunction of two fresh bits. Here
$X=\{x,z\}$. The profiles are
\[
     (\varnothing,\varnothing),\qquad
     (\{x\},\{u\}),\qquad
     (\{z\},\{w\}).
\]
The empty set of raw ones is required even though it is
not maximal for the edge $xz$ alone. Both additions would
activate a vertex. The three remaining functions of
$u,v,w$ are $v(u\lor w)$, $u\lor vw$ and $w\lor uv$.
Each has degree three and thus depth three. With unit fees
on $Y$ each has $D_A=6$, while an ordinary unit-price
evaluation costs three.
\end{remark}

\begin{proposition}\label{pr:list}
In time polynomial in $n,s$ one can list the profiles and, for
each occurring $A$, prepare a strategy for $G_A$ with computed
worst $K$-cost $d_A\le D_A$.
\end{proposition}
\begin{proof}
For each $J$, start with the zero assignment on $Y$ and the
one-set $J$ on $X$. Enlarge its one-set to a maximal zero of
the entire graph. No activated vertex can be added. Thus $A$
is contained in some negative term $N$ of the graph. Every
slot of $N\cap Y$ contributes at least two in~\eqref{eq:negative},
so
\begin{equation}\label{eq:power}
                    2^{|N\cap Y|}\le 2v .
\end{equation}
The gate has at most $s$ negative terms. For each subset $A$
generated this way that includes all singleton terms of $Y$,
permit only the vertices of $X$ with no neighbor in $Y\setminus A$.
Set all other $X$ and all $Y$ low, and list the maximal zeros
on the permitted vertices by projecting the signed terms.
Retain those $J$ with $A(J)=A$. This gives the profiles without
omission. Remove repetitions.

For a given $A$, test the activated vertices, with only the zero
answer continuing at each test. On the rest use
Theorem~\ref{th:cover} with a minimal vertex cover $C$ found
by deletion. These steps have worst $K$-cost at most $D_A$.
Indeed, on fixing $A$ low, any optimal comparison must still
query every member of $A$ on a zero input. Pruning these
queries yields a tree for the remaining graph. The maximum-cost
zero-input observation gives the comparison, also when the
remaining graph is empty.

The set $A\cup C$ is a negative term of $G_A$. The composition
with this gate is a restriction of $F$. Thus~\eqref{eq:negative}
and~\eqref{eq:slack} give
\begin{equation}\label{eq:coverbudget}
      \sum_{i\in A\cup C}K_i
       \le P\sum_{i\in A\cup C}\log U_0(J_i)
       \le P\log(2v).
\end{equation}
The first inequality also holds for the weak slots since they
have fee one and $U_0=2$. A constant zero residual needs no
tests. This proves the running time. All costs stored
by this procedure have polynomial bit length. Even the sum
of all slot fees is at most $nP\log(2v)$.
\end{proof}

\subsection{The aggregate bound}

The following two estimates will be proved in
Sections~\ref{sec:moment} and~\ref{sec:largest}. The first
does not require~\eqref{eq:trial}.
\begin{theorem}\label{th:aggregate}
In a live graph task the profile prices satisfy
\begin{align}
     \sum_{J,A} 2^{\floor{e_{J,A}/128}}
         &\le (4v)^4,\label{eq:mom}\\
     e_{J,A}+253 &\le M \qquad\text{under \eqref{eq:trial}}.
                                                   \label{eq:each}
\end{align}
Consequently, under~\eqref{eq:trial},
\begin{equation}\label{eq:whole}
                   2^{240}\sum_{J,A}2^{e_{J,A}}\le \co(F).
\end{equation}
\end{theorem}

To derive~\eqref{eq:whole} from the two estimates, write
$e=e_{J,A}$. Since $e-\floor{e/128}\le127e/128+127/128$,
\begin{align*}
 \log\sum_{J,A} 2^{e_{J,A}}
   &\le 4\log(4v)+\frac{127}{128}(M-253+1)\\
   &\le 8+\frac{M}{128}+\frac{127}{128}(M-252)
    \le M-240 .
\end{align*}
The coefficient of $M$ in the last line is one. This will
keep the coefficient of $\log s$ independent of the nesting.

\subsection{How the learner spends the weights}

Give profile $(J,A)$ weight $2^{d_A+|A|}$, and let $W$ be the
sum of the initial weights. This is a positive integer. There
is a profile extending the empty set. For example,
Remark~\ref{rem:profiles} gives $W=2^3+2^4+2^4=40$. Retain profiles containing
every one seen in $X$, ignoring answers zero.

\begin{lemma}\label{le:greedy}
There is a strategy for the graph task of fee at most
$\floor{\log W}+1$.
\end{lemma}
\begin{proof}
First resolve all terms entirely in $X$. If one is already
true, output one and stop. Otherwise choose any such term still
possible, meaning no member is known to be zero. At least one
unqueried member is absent from at least half the weight of the
retained profiles. Indeed, no profile contains the whole term,
all contain the previously observed ones, and the term has at
most two members. Probe such a position. Each one answer costs
at most one mistake and at least halves the retained weight.
We check for a true term before proceeding to the next probe.

If no $X$-term remains possible, probe still unknown $X$
positions only while their answer one could activate a new
vertex of $Y$. Count at most one mistake per newly activated
vertex. When this stops the problem is exactly $G_A$ for the
current activated set $A$. Use the plan giving $d_A$.

At any stage before an $X$-term is true, the observed ones
extend to a retained profile with exactly their activated set.
Thus an exit to $G_A$ after $r$ one answers in the first stage
satisfies
\[
                      W\ge 2^r 2^{d_A+|A|}.
\]
This pays for the first stage, the additional activations and
the entire $Y$ plan. At an early positive stop the final
mistake can cost a further unit after the last nonempty set
of profiles. The same bounds cover prefixes. In particular,
stopping within a disjunction before a one has been seen
incurs no cost for that disjunction. A full $Y$ request can be
charged when it starts.
\end{proof}

Only the plans for the distinct activated sets and the table
of profiles are needed. The first two stages can be run from
the history in polynomial time per step. The learner does not
enumerate all histories. The weights have polynomial bit length
by Proposition~\ref{pr:list}.

\begin{proposition}\label{pr:graph}
Given child plans satisfying~\eqref{eq:fee}, one can prepare
a plan satisfying the same invariant at the graph gate in
polynomial additional time.
\end{proposition}
\begin{proof}
Handle constants and chains first. Prepare the ordinary trial.
Also, for each strong input with an available cube test as
in Lemma~\ref{le:hull}, try the pins first. On success call
just that input. On failure use the ordinary trial on the
restriction with that input set to zero, replaying known bits.
Use the maximum of the input fee and one plus the fee of this
last trial. A constant restriction has fee zero.
Take the least certified fee among all trials.

When~\eqref{eq:trial} holds in the original problem, the ordinary
trial costs at most $M-239$ by~\eqref{eq:whole} and
Lemma~\ref{le:greedy}. Otherwise the exceptional large slot must
have the cube test. On failure no other slot can be large
relative to the original $v$, so the same bound applies to a
live failure trial. On success use restriction monotonicity of
$M$. This proves~\eqref{eq:fee}. It is harmless to raise a
computed nonconstant fee to at least one.
\end{proof}

\section{A fourth moment over profiles}\label{sec:moment}

We prove~\eqref{eq:mom}. All the comparisons below are with
trees that may switch freely among the blocks. They are used
only to prove the bounds, and no probability in this section
is a sampling requirement for the learner.

\subsection{A restricted comparison tree}

Pin each disjunction slot in $X$ to a literal by leaving one
bit free and setting the rest low. In each weak slot choose a
positive term of size at least two. Such a term exists since
the slot is not a disjunction. Set the exterior low and all
but two members of the term high. On the remaining two bits
the function is AND, by minimality. Keep every strong slot
unchanged. Disjointness permits these restrictions simultaneously.
Take a fresh exact comparison tree for the resulting function
with at most $v$ cherries. We may prune constant subtrees and
remove irrelevant tests in any remaining function.

A strong slot stays \emph{undecided} in the comparisons as
long as its remaining function is live. When tested, if at
least one block cofactor is live, only answers keeping the
block live will be used. Both logical values are still
attainable after any such answer. If neither cofactor is
live, the slot is a literal of the tested bit. Its value
can then be chosen. Once it is determined no other bit of
the slot is needed.

\begin{lemma}\label{le:leaves}
At most $4v$ zero leaves can be reached under this rule for
the strong slots, even without a rule for the other tests.
\end{lemma}
\begin{proof}
Group the raw bits of each strong slot into one block. Count
each bit of $X$ and each of the two bits of a weak slot
separately. Every one input has a certificate using at most
four blocks, obtained from a satisfied term of size at most
two in the graph gate. Here a certificate using specified
blocks may fix all their bits.

More generally, at a live subtree with $c$ cherries and such a
bound $k$ on positive certificates, the number of reachable zero
leaves is at most $kc$. A cherry has one zero leaf and $k\ge1$.
When both children are live, use the same $k$ at each and add.
If just one child is live, it suffices to discuss a reachable
zero leaf at the other child. The test then determines the
entire remaining output of its block. Indeed, at a strong slot
an answer keeping the slot live preserves a nonconstant overall
function, since both logical values are available independently
and the slot is relevant. An answer killing the slot would not
be used if a live cofactor were available. The other kinds of
block here are single bits.

Every positive certificate must use the tested block since the
opposite answer forces zero. On the continuing branch the block
has no further effect. Thus every positive input there has a
certificate on at most $k-1$ blocks. To see this directly, first
complete the given certificate on that block and then use
independence of its remaining bits. The count is at most
$1+(k-1)c\le kc$. This proves the induction.
\end{proof}

\subsection{A path for a specified profile}

Fix a profile $(J,A)$. For the comparison only, set the answers
in $X$ by $J$. On the remaining $Y$ function maintain the
following adversary. When a logically relevant $i$ is requested,
choose an answer leaving zero possible so that
\begin{equation}\label{eq:adversary}
            K_i+1+D_{\rm next}\ \ge\ D_{\rm current}.
\end{equation}
Here $D$ is optimal worst cost with prices $K_i+1$ on zero
inputs of the current restriction. This is the same optimum
as for all inputs, by Section~\ref{sec:matching}. The inequality
holds for any relevant next request by the minimax recurrence.
If a request is irrelevant, take answer zero and charge nothing
to the adversary. Use deterministic tie breaking.

Perform a random experiment on the comparison tree.
\begin{enumerate}
\item At a probe of $X$, follow the prescribed bit.
\item At the first bit of a weak slot, choose the logical answer
now by the adversary. For one use the word $11$. For zero
choose uniformly between the two words $01,10$. Store the
chosen word for any later probe of the second bit.
\item If a strong slot currently has block function $B$ with
cofactors $B_0,B_1$, put $w=V(B)$ and $w_a=V(B_a)$.
If $w_0+w_1>0$, choose answer $a$ with probability
$w_a/(w_0+w_1)$. This is at most $w_a/w$ since
\[
                w\le\max\{1,w_0+w_1\}=w_0+w_1 .
\]
Otherwise the block is a literal, with $w=1$. Request the logical
value from the adversary and take the bit giving that value.
\end{enumerate}

The prescription always leads to a zero leaf. At every step it is
possible to complete $X$ as prescribed, realize the logical
decisions made thus far and set the remaining logical positions
independently. For a weak zero committed in advance this assertion
uses the stored word. For an unresolved strong slot it uses the
live cofactor. The adversary keeps zero possible on this product
of choices. At the leaf the residual on the remaining positions
is constant zero. Consequently~\eqref{eq:adversary} sums to a
cost at least $D_A$ over the relevant logical requests.

Write $S$ for the set of strong slots determined on this path,
$h=|S|$ and $B_*=\prod_{i\in S}v_i$. Include any determined
strong slot that was irrelevant to the specified profile.
Let $z$ count weak slots with a zero word chosen, including
irrelevant ones, and $o$ weak slots with answer one.

\begin{lemma}\label{le:receipt}
Every such path satisfies
\begin{align}
          o+|A| &\le z+h,\label{eq:tokens}\\
          e_{J,A} &\le \sum_{i\in S}(K_i+3)+4z
                  \le P\log B_*-137h+4z.\label{eq:receipt}
\end{align}
\end{lemma}
\begin{proof}
A mandatory vertex is one whose singleton is a remaining term.
Initially these are the vertices in $A$. Until tested, a mandatory
vertex remains mandatory whenever zero remains possible.
Every weak answer one is given at a relevant, nonmandatory
vertex. There is a live edge from that vertex to another
nonmandatory vertex. Its other endpoint becomes mandatory.
Different such answers therefore produce different new mandatory
vertices, none in $A$. Every mandatory vertex must eventually
be requested and given zero. This proves~\eqref{eq:tokens}.

Now $D_A\le\sum_{i\in S}(K_i+1)+2(z+o)$, since the weak fees are
one. Add $|A|$ and use~\eqref{eq:tokens}. The last inequality
follows from~\eqref{eq:slack}.
\end{proof}

\subsection{How many profiles can use a leaf?}

For each profile $p=(J,A)$ let $p_{\ell}$ denote its probability
of reaching zero leaf $\ell$. Although we have fixed $p$ in
the experiment, we will now compare these probabilities for
different profiles. At a fixed leaf, $S$ and $h$ are determined
by the raw path. Let $l$ be the number of weak slots with a zero
bit actually observed on the path. For any profile reaching the
leaf, $l\le z$.

\begin{lemma}\label{le:mass}
For a profile reaching $\ell$,
\[
                 p_{\ell}\le 2^{-z}/B_* .
\]
At most $2^{h+l}$ profiles have positive probability of reaching
that leaf.
\end{lemma}
\begin{proof}
For this profile the path determines the random choices up to
the leaf. In particular the first probe of a weak zero distinguishes
the two words even if the other bit is never read. The logical
decision, including whether the word is a weak zero, is
determined before that random choice. At a strong slot, multiply
the bounds $w_a/w$ until the literal stage. They telescope to
$1/v_i$ for a determined slot, and to a number at most one in
an unfinished slot by restriction monotonicity. This proves the
probability bound.

Every $i\in A$ is physically forced to zero at the leaf. Indeed
we can complete $X$ by $J$, and an unforced slot could independently
be made one, contradicting the zero leaf. Thus $A$ is contained
in the union of $S$ and the $l$ observed weak zero slots. This
gives at most $2^{h+l}$ choices.

For fixed $A$, recover $J$ by taking the observed ones of $X$
and adjoining \emph{every} unqueried member of $X$ having no
neighbor in $Y\setminus A$. This can be done simultaneously.
All completions of the leaf are zero, so the resulting set
contains no $X$-term. Its activated vertices are in $A$.
It contains $J$ and hence equals $J$ by maximality. Here we use
that a mixed edge has just one raw endpoint and forces just
one other vertex. This proves uniqueness for fixed $A$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:mom}]
At a fixed leaf use $e_p=e_{J,A}$. For each reaching profile,
Lemmas~\ref{le:receipt} and~\ref{le:mass} give
\[
 p_{\ell}^4\,2^{\floor{e_p/128}}
  \le B_*^{-4}2^{-4z}B_*^4 2^{-137h/128+4z/128}
  \le 2^{-h-l}.
\]
Thus the sum over all profiles at the leaf is at most one.
For $L_0$ reachable zero leaves and a fixed profile, two
applications of Cauchy--Schwarz give
\[
          1=\left(\sum_\ell p_{\ell}\right)^4
                       \le L_0^3\sum_\ell p_{\ell}^4 .
\]
Multiply by $2^{\floor{e_p/128}}$ and sum over the profiles.
The bound is $L_0^4\le(4v)^4$ by Lemma~\ref{le:leaves}.
\end{proof}

\section{Bounding the largest profile price}\label{sec:largest}

The fourth moment estimate already has a polynomial right hand
side. Using it by itself to pay for an entire profile would be
too expensive under iteration. We now obtain an independent
bound on each profile. Keep the same fixed $X$ assignment and
the same logical adversary, but change the choices of physical
branches.

\begin{lemma}\label{le:path}
For each profile there is a path satisfying
Lemma~\ref{le:receipt} and
\begin{equation}\label{eq:both}
                    B_*\le v,\qquad 2^z B_*\le 2v .
\end{equation}
\end{lemma}
\begin{proof}
At a live node with $c$ cherries let the two child counts be
$c_0,c_1$. When probing a strong slot with a live cofactor,
choose a live block answer $a$ with
\[
                         c_a/c\le w_a/w .
\]
Such an answer exists since $c_0+c_1\le c$ and
$w_0+w_1\ge w$ in this case. A live block answer has a live
overall child, as in Lemma~\ref{le:leaves}. The inequality
uses the minimum cherry counts of the \emph{block} and the
actual counts of the \emph{comparison subtrees}. These are
different optimizations.

At the first probe of a weak slot assigned zero, either bit
can be used. Choose the child with fewer cherries, committing
the other bit to complete a zero word. If the child is live,
this step costs a factor at most $1/2$ in the ratio of the
remaining cherry counts. If it is a leaf, it is the very last
step. All other choices are as before.

Multiply the ratios up to the last live subtree. It has at
least one cherry. Every determined strong block supplies a
factor at most $1/v_i$ through the probes preceding the literal
stage. This includes a block determined by the last test.
Unfinished blocks contribute factors at most one. All but at
most one of the first probes of weak zeroes supply a factor
at most $1/2$. This gives both assertions.
\end{proof}

\begin{proof}[Proof of \eqref{eq:each}]
Take the path of Lemma~\ref{le:path}. If $h=0$ then
$e_{J,A}\le4(1+\log v)$, sufficient since $v\ge2$. If $h\ge2$,
or if $h=1$ with $B_*\le v/2$, use
\begin{align*}
 e_{J,A}
   &\le P\log B_*-137h+4\log(2v/B_*)\\
   &=P\log v-137h+4-(P-4)\log(v/B_*).
\end{align*}
For $h\ge2$ the right hand side is at most $P\log v-270$.
For one such smaller input the logarithmic loss alone is
at least $508$.

The remaining case is $S=\{i\}$ with $v_i>v/2$. Then $2^z<4$,
so $z\le1$. Using the first bound in~\eqref{eq:receipt},
\[
               e_{J,A}\le K_i+7\le M-253
\]
by~\eqref{eq:trial}. This completes the proof of
Theorem~\ref{th:aggregate}.
\end{proof}

\begin{remark}\label{rem:guard}
The cube test matters even at a small gate. Let $J=ab\lor cd$,
$Q=xy$ on separate bits and $F=J\land Q$. For $J$ and $F$
alike the triple $(V,U_0,U_1)$ is $(2,4,3)$. These numbers
follow by minimizing the defining recurrences over the first bit
and are checked again in Section~\ref{sec:checks}. The largest permitted
integer fee $\floor{M-220}$ is $355$ in both cases. Give $J$ this
valid fee. The unprotected trial gives $357$ since there is one
profile and the two-slot game costs $356$. The enabling set
$Q=1$ is a subcube. Predict its two pins first. On failure the
answer is zero, and on success one may still spend $355$.
\end{remark}

\section{The other gates and the output tree}\label{sec:assemble}

The earlier small-gate and dominant-test procedures can be used
with~\eqref{eq:fee}. We record the details because a change of
coefficient at each application would reintroduce a height
dependence.

\begin{lemma}\label{le:other}
At a dominant test, a plan satisfying~\eqref{eq:fee} can be
prepared in polynomial additional time. At a gate on $m\le d$
slots the additional time is $2^{O(d+L)}\poly(n,s)$ for a
common horizon $L$. These assertions assume the corresponding
input and continuation plans with the same invariant.
\end{lemma}
\begin{proof}
Throughout, handle constants and chains first.

\emph{Dominant tests.}
Let $J$ be the function in the tested slot and write the
composition as $F(x,z)=Q_{J(x)}(z)$. The two branches may share
variables in $z$. Changing one raw side bit changes at most one
slot, in the same direction. Hence the formal tested slot
dominates each raw side bit. Apply the product and directional
bounds of~\cite[Lemmas~6.1 and 6.2]{Substitution} to obtain
\begin{align*}
 V(F)&\ge V(J)\max\{1,V(Q_0)+V(Q_1)\},\\
 U_b(Q_b)&\le V(F),\quad 2V(Q_b)\le U_b(F)
\end{align*}
where the second line is used for a live $Q_b$ and a noncube
$b$-fiber of $J$.

If $J$ is a literal, choose the prediction minimizing the larger
of the two continuation fees including the possible mistake.
For comparison, predicting the side with larger $V(Q_b)$
leaves any mistaken continuation with at most half the parent
cherry count. Apply Lemma~\ref{le:savings} or the allowance of
two units at a nonchain parent. A nonliteral chain $J$ makes
a subcube fiber free whenever one exists. A result that can
cost one then has a noncube fiber, so the second line and
Lemma~\ref{le:savings} pay the unit at a live continuation.
There is room for the unit also at a constant continuation.

Suppose $J$ is strong. With $V(Q_0)+V(Q_1)\ge2$ use $J$ first.
A strong continuation gives two fees with total at most
$P\log V(F)-280$ by~\eqref{eq:slack}. Otherwise the product
bound halves $V(J)$ relative to the parent, paying for the
continuation. If the sum is less than two, we have either $J$
itself or an AND or OR of $J$ with a chain. In the latter
case \emph{test the chain first}. Both inputs are dominant in
these two operations, so the chain rule just proved applies.
Remark~\ref{rem:guard} illustrates why the order matters.

\emph{Small gates.}
Use the planner of~\cite[Section~7]{Substitution}. It can
interleave raw probes of chain slots and request a strong slot
at cost $K_i$ on either outcome. For the minimax table, treat
a strong request as one action. Each action consumes at least
one bit of the virtual history. Store the remaining number
of actions and the known values or unresolved status of the
slots. Each unfinished chain has only one continuing word for
each prefix length. The sum of those lengths is at most $L$.
Thus there are at most
\[
                    (L+1)3^m\binom{L+m}{m}
\]
states. Stop at a determined answer or on exhaustion. For
each possible next action minimize the maximum of the two
child costs including the charge for that answer. Include
the choice of prediction at a raw probe. Truncation of a
strategy that is correct on all inputs gives a competitor
for this minimization.

For the bound, apply~\cite[Lemma~7.1]{Substitution}. There is
a comparison strategy such that on each path the product $B_*$
of the $v_i$ of the $h$ requested strong slots and the number
$t$ of chain mistakes satisfy
\[
                     B_*\le v,\qquad 2^t B_*\le 2v.
\]
This comparison also holds on a one-slot restriction with the
same upper bound $v$ from the parent. Thus the price is at most
\[
             P\log B_*-140h+1+\log(v/B_*).
\]
For $h=0$, for $h\ge2$, or for $h=1$ with $2B_*\le v$,
this is at most $P\log v-221$. Otherwise one strong slot is
large and $t\le1$. A noncube enabling set pays for that unit
by Lemma~\ref{le:hull}. For the cube case try the preliminary
test as in Proposition~\ref{pr:graph}. On failure the large
slot disappears. The spare unit in the earlier cases covers
the failed pin. The minimum over the certified options gives
the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Recover the expression by Proposition~\ref{pr:recovery}.
Return any constant target immediately, including the case
$s=1$. Write
\[
            B=P\ceil{\log s},\qquad a=\ceil{\log(2/\eps)},
                    \qquad L=3(B+a).
\]
Use the same $L$ for the entire construction. Bind each
initial position to its literal. At a substitution, compile
the inserted expression first, and bind the relevant position
of the outer expression to its plan. At a dominant test
compile both branches without the tested binding. The term
lists of the bound functions allow recognition of chains
before planning a gate. Use Proposition~\ref{pr:graph} for
graph gates and Lemma~\ref{le:other} for the other operations.
By induction the fee satisfies~\eqref{eq:fee} throughout. Since
$2V(f)\le s$, the root fee is at most $B$.

We specify the execution accounting. Plans for completed
subexpressions can be stored by reference. A test uses only
one continuation on any given input. Slots in a gate are
disjoint. Apart from preliminary pins the planned actions in
a gate concern distinct slots or successive distinct bits
of the same chain. A strong request in a small-gate table
consumes at least one raw position from its own support, even
if its continuation is interrupted. Earlier answers are stored.
When a pin has failed, replay the earlier answers in the
fallback plan without a new query, prediction or charge.
Ignoring the prior pin check, the fallback plan itself has
its own fresh history. Each virtual probe in that history
either adds a fresh bit to the actual history or uses a
distinct position already present there. The same bound holds
inductively inside its calls. Thus if a local horizon is
exhausted, at least $L$ distinct raw positions are already
known globally. This is the replay convention of
\cite[Section~8]{Substitution}. One may use the support size
as the horizon if smaller, since with all needed bits fixed
the output is determined.

The preparation visits each recovered occurrence with its
incoming bindings. Alternative continuations share the plans
for those bindings. The pin checks query raw bits directly.
After failure there is just one fallback computation for
that history. On a single execution one can replay the plans
in polynomial time in the syntax size, the plan sizes and $L$.
Indeed a call at a gate is made at most once to any whole
slot, and the two branches of a test are alternatives.
One may also recompute the next fresh probe from the root
after each answer.

Now branch on both answers to every fresh probe and copy
the continuation at each use. Output the determined label
at every completed leaf, and zero at an unresolved leaf at
depth $L$. This yields an ordinary tree of at most $2^L$
leaves. All steps, including writing these copies, fit in
$2^{O(d+L)}\poly(n,s)$ time.

On a uniform input each fresh bit is fair conditional on its
history, which includes its prediction. Pad early stops to
length $L$ with independent fair bits and arbitrary predictions.
For the resulting mistake count $Z$, iterated conditioning
gives $\EE[2^{-Z}]=(3/4)^L$. An unresolved path has $Z\le B$.
Thus its event has probability at most
\[
          2^B(3/4)^L\le 2^{-a}\le\eps/2,
\]
using $(3/4)^3\le1/2$. Every completed leaf is correct.
The same proof permits replacing $B$ in the final writing
cutoff by the computed root fee. No membership queries are
used after recovery.
\end{proof}

\section{Examples and limits}\label{sec:examples}

\subsection{Unbounded height in a previous guarantee}

For $m\ge4$, use the clique with its private neighbors from
the introduction. Define $F_0$ to be a literal. For $t>0$
put disjoint copies of $F_{t-1}$ at the first two clique
vertices, and fresh literals elsewhere. With a fixed $m$ in
each instance, write $n_t$ for the number of variables and $s_t$
for a leaf bound. We may use
\[
     n_0=1,\quad n_t=2n_{t-1}+2m-2,\qquad
     s_0=2,\quad s_t=\binom m2 s_{t-1}^2 .
\]
To check the leaf bound evaluate the two recursive slots first.
With answers $00$, scan the remaining clique and the private
neighbor of a unique selected vertex if needed. This costs
$1+\binom{m-2}2+2(m-2)=\binom m2$ leaves. With $01$ or $10$,
test the disjunction of the other $m-2$ clique bits and the
appropriate private bit, using $m$ leaves. With $11$ no more
tests are needed.

By~\cite[Lemma~9.1 and the last example of Section~9.2]{Width},
the minimum marked height for width two and $d<2m$ is $t$.
The two copies cannot both be marked, and the module argument
in that lemma forces the same top gate in the reduced
expression. Taking $m=4^t$ for the instance of height $t$
gives
\[
              \log s_t=O(2^t\log m)=o(m),
                  \qquad \log n_t=o(m).
\]
Thus at fixed accuracy even a logarithmic small-gate allowance
need not give bounded marked height. Theorem~\ref{th:main}
applies with $d=2$. This comparison is with a sufficient
condition for the earlier algorithm. It gives no lower bound
for the actual time taken by that algorithm.

\subsection{A gate that still requires large arity}\label{sec:limit}

A different family shows why the expression hypothesis cannot
be inferred just by comparing $d$ to the logarithm of the leaf
bound. A \emph{module} on a set of positions $B$ means that the
function factors through one increasing Boolean function of
$B$, used as a single input on the exterior. Equivalently all
nonconstant sections on $B$ coincide.

\begin{proposition}\label{pr:prime}
For integers $k\ge3$ and $m\ge3k$, arrange $m$ positions on
a circle. Accept when the selected set contains a $k$-set
other than $k$ consecutive positions. The resulting function
has an ordinary tree of at most $(m+1)^{k+1}$ leaves and
belongs to $\class_d$ only for $d\ge m$.
\end{proposition}
\begin{proof}
The positive terms are exactly the allowed $k$-sets.
Any $k-1$ positions belong to at most two consecutive $k$-sets.
Indeed two distinct such intervals with intersection of size
at least $k-1$ differ by one shift along the circle. Three
pairwise such intervals are impossible since $m\ge3k$.
No set of size $k+1$ can have all its $k$-subsets consecutive.
Thus the tree may stop after $k+1$ ones or on exhaustion of
the positions. Its leaves inject into the subsets of size
at most $k+1$ by the positions of the observed ones. This
proves the size bound, for example by padding an increasing
list with a dummy symbol. Every negative term has size at
least $m-k$.

All positions occur. No two are interchangeable. To see this,
orient the circle so that from $i$ to $j$ the forward distance
is at most $m/2$, and take the interval ending at $i$. Replace
$i$ by $j$. This gives an allowed set since the other possible
completion of the remaining $k-1$ positions lies $k$ steps
\emph{behind} $i$. The original interval is forbidden.
Rotation symmetry gives equal numbers of positive terms
through each vertex. If $i$ dominated $j$, replacing $j$ by
$i$ would inject the positive terms through just $j$ of the
pair into those through just $i$. Equality of the two counts
would make the transposition a symmetry. Hence no vertex
dominates another.

We next rule out a module $B$ with $2\le |B|<m$. Suppose the
exterior has at least $k-1$ positions. If $|B|\ge3$, choose
any $k-1$ exterior positions. Some member of $B$ gives an
allowed completion. For $|B|=2$, fix one of its members and
choose $k-1$ exterior positions that do not form an interval
with it. Such a choice exists since there are
$\binom{m-2}{k-1}>k$ choices and only $k$ intervals through
the member. Thus some positive term contains just one member
of $B$. Fix its exterior ones and set all other exterior
positions low. The section is live. If there is a module, every inner
positive term can be substituted for the single member
with the same exterior by the substitution rule. All resulting positive terms
have size $k$, so each inner term is a singleton. Every member
of $B$ is relevant. The module would be a disjunction, giving
interchangeable vertices.

If the exterior has fewer than $k-1$ positions, $B$ has more
than $k$ positions. At exterior zero there is an allowed
$k$-set inside $B$. With one exterior bit high there is an
allowed completion using just $k-1$ positions of $B$, by the
same interval count. Both sections are live and they differ.
This excludes the remaining modules.

Suppress irrelevant variables, constants, unary projections
and vacuous substitutions. A genuine substitution into a
live position, with another exterior position relevant, gives
a proper module. A dominant root and both types of graph gate
are also excluded. The remaining alternative is an ordinary
small gate containing all $m$ positions.
\end{proof}

For example $k=\floor{\sqrt m}$ gives growing minimum widths
of both signs while $\log((m+1)^{k+1})=o(m)$. Even with
$\eps=(m+1)^{-k-1}$ the logarithmic arity allowance is
insufficient for this representation. The example itself
is easy with knowledge of the family. Reading to $k+1$ ones
as in the proof gives a fixed tree shape. Its leaves can be
labeled by one membership query apiece without knowing the
cyclic order. Only the representation is obstructed.

\section{Reproducibility and remaining questions}\label{sec:checks}

\subsection{Finite tests}

The accompanying Python implementation takes a callback from
input words to bits. The recovered expression, the schedules
and the comparison tree are absent from the output, which has
only bit tests and Boolean leaves. The following checks use
additional information in the verifier.

For all $7{,}780$ increasing functions in dimensions zero
through five we supplied the minimum leaf count and used
$d=2$. An independent parser that tries the possible modules,
dominant tests and gate descriptions agrees with all decisions
of the learner. There were $5{,}590$ successes and $2{,}190$
cases outside the class for this $d$. The successful trees
agreed at every input. In $745$ cases the tree was larger
than a smallest one.

A second test substitutes disjoint blocks at gates of arities
two through four, up to seven bits in total. The blocks are
literals, two-bit conjunctions and disjunctions, three-bit
majority and the two orderings $a\lor(b\land c)$ and
$(a\land b)\lor c$. For a strong block the verifier raises the
fee to $\floor{M(J_i)-220}$. It computes the costs $V,U_b$ by
trying every raw first probe, minimizing each recurrence
separately. It computes $D_A$ directly by trying every next
logical probe. This test covered $15{,}115$ nonchain
compositions and $38{,}550$ profiles. The verifier also checked
\eqref{eq:mom} with each exponent rounded \emph{up} instead,
which is a stronger check on this finite collection. There
were $1{,}635{,}400$ pointwise checks and $888$ additional
short-horizon tests. Separately, among $1{,}532$ graph and
price combinations on three through five vertices the matching
plan cost more than the optimum in $179$ cases, always within
the bound of Theorem~\ref{th:cover}.

For the recursive examples of Section~\ref{sec:examples} the
learner received no gate descriptions. The table lists distinct
membership queries. The last row uses the same construction
with $m=2$, where one takes $s_t=2s_{t-1}^2$ in the simple
size bound.
\begin{center}
\begin{tabular}{rrrrrr}
\hline
$m$ & $t$ & $n$ & Queries & Output leaves & Depth\\
\hline
4 & 1 & 8 & 196 & 15 & 5\\
4 & 2 & 22 & 4,526 & 443 & 14\\
2 & 3 & 22 & 5,301 & 3,078 & 18\\
\hline
\end{tabular}
\end{center}
A leaf check verifies that no bit repeats on a path and that the
two extreme completions of each leaf agree with its label.
By monotonicity these trees are exact.

To test a nontrivial cutoff, take a five-cycle and substitute
a disjunction of $23$ bits for the first vertex. With the other
four vertices raw bits, $s=24\cdot16=384$ suffices. Use
$\eps=1/4$. On the function and its dual the learner returned
trees with $96$ leaves at depth $18$. The reported unresolved
mass in each case was $3/131072$. Exact counting gave $2{,}043$
and $1{,}029$ errors respectively out of $2^{27}$, both below
the certified allowance of $3{,}072$ points. To obtain the counts
one need only enumerate completions on the four individual
vertices at each leaf and count compatible completions of the
long disjunction by its value.

\subsection{Formal scope}

The Lean~4 development uses integer weights. It checks recovery
of a maximal assignment from its activated set and the raw
observations at a negative leaf, extension of a partial set of
ones, the halving step, the matching inequality and the size
bounds from negative terms. It also proves the bound for a
pruned comparison with a terminal block at each counted one-sided
exit, the two local choices at a live block and the path product
inequality. With probabilities cleared to a common denominator
it proves the fourth moment calculation from the finite path
records. It combines these records, the deterministic trace
estimates and integer interpolation to obtain~\eqref{eq:whole}.
There is a separate proof of uniform error and size for a fresh
tree satisfying the prediction bound.

The passage from an arbitrary expression and comparison tree
to the specified records, the assembly and running time of the
algorithm, and the examples are proved in writing. The
formalization covers components of the proof. It does not
establish Theorem~\ref{th:main} end to end or verify the
translation into Python.

\subsection{Remaining question}

Theorem~\ref{th:main} removes the height condition at width two.
The distinction between mixed and unmixed edges matters. With
a term $x_i x_j y$ a dormant $y$ can require avoiding a pair
of unqueried $X$ vertices simultaneously. At a leaf fixing
just $y=0$ for this single term, either of $\{x_i\}$ and
$\{x_j\}$ is a maximal extension with empty activated set. With a term
$x_i y_j y_l$ a selected $x_i$ can impose an edge on $Y$
without forcing either endpoint. Even a successful extension
of the graph calculation to each fixed width would still need
a discovery argument for large gates of unbounded width in
both orientations. The polynomial-time proper learner of
\cite[Section~4]{BLQTopen} under just the leaf and monotonicity
promises remains to be found.

\subsection*{Contributions}
Nazeeh Abdul-Hadi selected the problem and directed the focus
on a constructive monotone learner, verification and reproducible
publication materials. An AI assistant developed the arguments,
programs, formal proofs and manuscript. Separate AI reviews
examined the mathematics and the implementation. These were
internal checks. This preprint has not been refereed.


\clearpage
\begin{thebibliography}{99}

\bibitem{Substitution}
N.~Abdul-Hadi, \emph{Learning monotone decision trees by disjoint
substitution and variable comparisons}, preprint, 2026.
\href{https://github.com/nazeeh111/open-mathematics/blob/84c844b4d4a9349fe576383e7245f2746b80c17b/problems/23-decision-tree-learning/hierarchies/substitution.pdf}{Manuscript}.

\bibitem{Width}
N.~Abdul-Hadi, \emph{Learning monotone decision trees with hidden
DNF and CNF gates}, preprint, 2026.
\href{https://github.com/nazeeh111/open-mathematics/blob/49b62178767ff274faf8dc1013eb20a5aa226343/problems/23-decision-tree-learning/weighted-gates/branching.pdf}{Manuscript}.

\bibitem{Faces}
N.~Abdul-Hadi, \emph{Choosing restrictions for learning monotone
decision trees}, preprint, 2026.
\href{https://github.com/nazeeh111/open-mathematics/blob/f6cc0efcab2c4d58506427e12d5586ac92aa8fda/problems/23-decision-tree-learning/gate-rank/faces.pdf}{Manuscript}.

\bibitem{Forgetting}
N.~Abdul-Hadi, \emph{Forgetting tests in monotone decision tree
learning}, preprint, 2026.
\href{https://github.com/nazeeh111/open-mathematics/blob/23adc533153865c2ae5d2faf4be4be32f7b9ae70/problems/23-decision-tree-learning/gate-rank/restrictions.pdf}{Manuscript}.

\bibitem{Profiles}
N.~Abdul-Hadi, \emph{Learning monotone decision trees near the
extremal-point bound}, preprint, 2026.
\href{https://github.com/nazeeh111/open-mathematics/blob/5eba5e0ac08076eff8d1989b8a9f0e7f6db2bc68/problems/23-decision-tree-learning/gate-rank/profiles.pdf}{Manuscript}.

\bibitem{ReadOnce}
N.~Abdul-Hadi, \emph{Proper learning of monotone decision trees
via read-once formulas}, preprint, 2026.
\href{https://github.com/nazeeh111/open-mathematics/blob/04a532f0e39eddea3f692f95f9e1422062f3d32d/problems/23-decision-tree-learning/gate-rank/monotone.pdf}{Manuscript}.

\bibitem{AHKU}
S.~R.~Allen, L.~Hellerstein, D.~Kletenik and T.~\"Unl\"uyurt,
\emph{Evaluation of monotone DNF formulas}, Algorithmica
\textbf{77} (2017), 661--685. \doi{10.1007/s00453-015-0092-9}.

\bibitem{AA}
A.~Amarilli and Y.~Amsterdamer,
\emph{Worst-case analysis for interactive evaluation of Boolean
provenance}, 2022, \arx{2205.04224}.

\bibitem{BLQT}
G.~Blanc, J.~Lange, M.~Qiao and L.-Y.~Tan,
\emph{Properly learning decision trees in almost polynomial time},
2021, \arx{2109.00637}.

\bibitem{BLQTopen}
G.~Blanc, J.~Lange, M.~Qiao and L.-Y.~Tan,
\emph{Open problem: Properly learning decision trees in polynomial time?},
35th Conference on Learning Theory, Proc.\ Mach.\ Learn.\ Res.\
\textbf{178} (2022), 5619--5623.
\href{https://proceedings.mlr.press/v178/open-problem-blanc22a.html}{PMLR}.

\bibitem{BHH}
N.~H.~Bshouty, T.~R.~Hancock and L.~Hellerstein,
\emph{Learning Boolean read-once formulas over generalized bases},
J.\ Comput.\ System Sci.\ \textbf{50} (1995), 521--542.
\doi{10.1006/jcss.1995.1042}.

\bibitem{DM}
Y.~Dahiya and M.~Mahajan,
\emph{On (simple) decision tree rank},
full version, 2022, \arx{2209.12877}.

\bibitem{OS}
R.~O'Donnell and R.~A.~Servedio,
\emph{Learning monotone decision trees in polynomial time},
SIAM J.\ Comput.\ \textbf{37} (2007), 827--844.
\doi{10.1137/060669309}.

\bibitem{Wang}
M.~Wang, \emph{The cost of returning a decision tree under the
uniform distribution}, preprint,
\href{https://github.com/Lixiaoyiao/learning-theory-lean/blob/cb1a551860214020d9894b7d89ecf31aeef668ca/papers/09_cost_of_returning_decision_tree.pdf}{version of December 15, 2026}.

\end{thebibliography}
\end{document}